\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,enumitem}
\usepackage[authoryear,round]{natbib}
\PassOptionsToPackage{hyphens}{url}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{fancyhdr}
\setlist{nosep}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\Frac}{\operatorname{Frac}}

\newcommand{\QQ}{\mathbf Q}
\newcommand{\FF}{\mathbf F}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Der}{\operatorname{Der}}
\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/schemes-and-moduli-workbench}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}
\title{Formal smoothness of power-series rings,\\
after Grothendieck\thanks{AI-produced. The results were found, proved and written by a run of GPT-6 Astra (OpenAI, ChatGPT Pro
mode) and checked before posting by Claude Opus~5.5 (Anthropic) at effort max; see the closing paragraph for
who proved, wrote and checked what. No human has checked this text. To the extent that any rights exist in it,
they are dedicated to the public domain under CC0~1.0.}\\[0.6em]
\large Cohomology and motives IV: schemes, VI}
\author{}
\date{30 November 2026}
\begin{document}
\maketitle
\begin{abstract}
Grothendieck asked whether adic formal smoothness of a complete local
algebra persists when its topology is made discrete. His notes isolate
power-series rings and suggest different answers in the two
characteristics. Tanimoto subsequently classified formal smoothness of
a power-series ring over its coefficient ring. We deduce the formulation
for an arbitrary coefficient-field extension and give explicit obstructions
in the ordinary module of differentials. In characteristic zero this
module is never projective in positive dimension. In positive
characteristic, discrete formal smoothness is equivalent to separability
of the coefficient-field extension and finite absolute $p$-degree.
Grothendieck's finite-support argument also proves that infinitely many
coefficient differentials prevent a splitting of the coefficient map;
we state and prove this separately from nonprojectivity.
\end{abstract}

\section{Grothendieck's discrete-topology question}

This sixth paper returns from the SGA questions to the infinitesimal
algebra underlying the EGA themes of the volume. In his Montpellier
notes, cote~22, scans~020 and~022, Grothendieck asks whether a complete
Noetherian local algebra which is formally smooth for its usual topology
is still formally smooth for the discrete topology
\citep{Grothendieck22}. Scans~022--023 focus on
$K[[t_1,\ldots,t_n]]$ over a subfield $k\subset K$.
The distinction matters because the discrete lifting property tests
maps and infinitesimal modules with no continuity restriction.

All rings below are commutative and unital. Unless a topology is
explicitly specified, they have the discrete topology. An $R$-algebra
$S$ is \emph{formally smooth} if every $R$-algebra map $S\to C/J$,
where $C$ is any $R$-algebra and $J^2=0$, lifts to $S\to C$.
The $S$-module $\Omega_{S/R}$ is the ordinary module of K\"ahler
differentials, characterized by
$\Hom_S(\Omega_{S/R},M)=\Der_R(S,M)$ for every $S$-module $M$.
It is not the separated or completed differential module.
For an index set $J$, write $R^{(J)}=\bigoplus_{j\in J}R$ and
$R^J=\prod_{j\in J}R$; elements of the former have finite support.

A field extension is called \emph{separable} if each of its finitely
generated subextensions is separably generated. In characteristic $p$,
write $K^p=\{a^p:a\in K\}$. An \emph{absolute $p$-basis} of $K$ is a
family whose monomials with finite support and exponents less than $p$
form a $K^p$-basis of $K$. A \emph{relative $p$-basis} of $K/k$ uses
$kK^p$ in place of $K^p$, where $kK^p$ is the compositum inside $K$.
Finite absolute $p$-degree means $[K:K^p]<\infty$.

\begin{maintheorem}[The characteristic-zero obstruction]
\label{theorem-characteristic-zero-power-series-obstruction}
Let $k\subset K$ be fields of characteristic zero, let $n\geq1$,
and put $A=K[[t_1,\ldots,t_n]]$. Then the ordinary $A$-module
$\Omega_{A/k}$ is not projective, and in particular is not free.
Consequently $A$ is not formally smooth over $k$ for the discrete
topology. No finiteness assumption on $\Omega_{K/k}$ is required.
\end{maintheorem}

This proves the positive-dimensional version of Grothendieck's
presumption in scan~023. The obstruction already occurs for
$\QQ[[t]]/\QQ$: a nonzero differential is divisible by every power
of $t$, whereas a projective module over a $t$-adically separated
ring cannot contain such an element.

\begin{maintheorem}[The relative form of Tanimoto's criterion]
\label{theorem-positive-characteristic-power-series-criterion}
Let $k\subset K$ be fields of characteristic $p>0$, let $n\geq1$,
and put $A=K[[t_1,\ldots,t_n]]$. Then
\[
 A\text{ is formally smooth over }k
 \quad\Longleftrightarrow\quad
 K/k\text{ is separable and }[K:K^p]<\infty.
\]
If these conditions hold, an absolute $p$-basis
$c_1,\ldots,c_r$ of $k$ extends to an absolute $p$-basis
$c_1,\ldots,c_r,b_1,\ldots,b_s$ of $K$, and
\[
 \Omega_{A/k}
   =\bigoplus_{j=1}^s A\,db_j\ \oplus\
       \bigoplus_{i=1}^n A\,dt_i.
\]
\end{maintheorem}

The condition is absolute. Finiteness of a relative $p$-basis alone
does not suffice over an arbitrary imperfect base. For example,
$k=K=\FF_p(s_1,s_2,\ldots)$ has empty relative $p$-basis over itself,
but $K[[t]]$ is not formally smooth over $k$. If $k$ is perfect,
then $k\subset K^p$, so finite relative and absolute $p$-degree
coincide. This separates the perfect-base reading of scan~022 from
its broader separable-extension reading.

\subsection{Credit and exact scope}

Grothendieck's scans~024--025 give the finite-support idea for the
coefficient-map nonsplitting proved in Proposition~\ref{proposition-coefficient-map-nonsplitting}.
The nonprojectivity consequence in
Proposition~\ref{proposition-infinite-coefficient-differentials}
requires a separate argument with a split embedding into a free
module. A nonsplitting assertion and a nonprojectivity assertion are
not interchangeable.

The case of the same coefficient field is already part of a substantially
more general theorem of \citet[Theorem~3.2, pp.~170--171]{Tanimoto1984}.
For a Noetherian ring $R$, he proves that $R[[t_1,\ldots,t_n]]$
is discretely formally smooth over $R$, for some or every $n\geq1$,
if and only if $R$ has positive characteristic and $R/qR$ is finite
over its subring of $q$th powers for each prime divisor $q$ of that
characteristic. His term ``smooth'' in that paper means discrete
formal smoothness, without a finite-presentation assumption
\citep[p.~164]{Tanimoto1984}.

Tanimoto's Theorem~2.1 also treats local algebras over coefficient
subfields for which the residue extension is separable and the
relative differential space is finite-dimensional. Theorems~A and~B
are stated without that finiteness restriction. The proofs here make
the infinite-differential and infinite absolute-$p$-degree obstructions
explicit. The relative classification is a short deduction of Tanimoto's
theorem. The differential-basis calculation also verifies the
hypotheses of the published $p$-basis criterion in EGA.

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.24\textwidth}>{\raggedright\arraybackslash}p{.32\textwidth}>{\raggedright\arraybackslash}p{.36\textwidth}@{}}
\toprule
Statement & Established source & Form used here\\
\midrule
Adic power-series smoothness & EGA $0_{\mathrm{IV}}$, 19.3.4 &
The topological comparison underlying the question\\[0.35em]
Same-ring discrete classification & Tanimoto, Theorem~3.2 &
Cited in its full Noetherian scope\\[0.35em]
Infinite coefficient nonsplitting & Grothendieck, cote~22, scans~024--025 &
A complete finite-support argument and a separate nonprojectivity result\\[0.35em]
Positive-characteristic lifting & EGA $0_{\mathrm{IV}}$, 21.2.7 &
Finite power-series coefficient assembly verifies its hypotheses\\[0.35em]
Field-extension criterion & Cohen; EGA $0_{\mathrm{IV}}$, 19.6.1 &
Separability is required independently of the size of differentials\\
\bottomrule
\end{tabular}
\end{center}

\citet[Remark~3.32 and Example~4.11]{DattaOlander2025} give related
ordinary-differential obstructions for
$k[t]_{(t)}\to k[[t]]$ when $[k:k^p]=\infty$, and for
$\QQ[t]_{(t)}\to\QQ[[t]]$ in characteristic zero. Their source
is the localized polynomial ring, so these are completion maps,
distinct from the coefficient-field maps considered here. The finite
coefficient-field mechanism in Remark~3.32 is the same one made
explicit in Lemma~\ref{lemma-frobenius-coefficient-obstruction}.

The ordinary and completed differential modules can behave differently.
For every field $K$, EGA $0_{\mathrm{IV}}$, 21.9.3 identifies
$\widehat\Omega_{K[[t_1,\ldots,t_n]]/K}$ with a free module of rank
$n$, where the completion uses the maximal-ideal topology
\citep{EGAIVone}. That statement does not imply projectivity
of the ordinary module in Theorem~A.
The present results answer the power-series cases of the archive
question. They do not classify every Noetherian algebra which is
formally smooth for some topology.

\section{Proof overview}

The negative arguments use two ways in which infinite information
cannot fit in a projective module. First, a projective module is a
direct summand of a free module. Each of its elements therefore has
only finitely many nonzero free coordinates. If the coefficient
field has infinitely many independent differentials, a single power
series can be chosen so that its derivative would have infinitely
many nonzero coordinates. This is the mechanism of Grothendieck's
nonsplitting argument, with an additional reduction modulo the
maximal ideal for the nonprojectivity assertion.

Second, every projective module over a separated ring is itself
separated for a principal-adic filtration. In characteristic zero,
formal differentiation of the exponential gives a differential in
every filtration step. A derivation obtained from a transcendence
basis detects that it is nonzero. The formal derivative and the
universal derivation play different roles in this argument.

In characteristic $p$, a series with infinitely many independent
coefficients from the base field gives the analogous infinitely
divisible differential. Its nonvanishing follows by comparing a
Laurent-series field with the compositum of its $p$th-power subfield
and its coefficient field. Every element of that compositum uses
only a finite extension of the coefficient $p$th-power field.

For the positive result, a finite absolute $p$-basis permits all
coefficients of a series to be assembled into finitely many
Frobenius-monomial components. Separability ensures that the base
field's $p$-basis remains independent. These are exactly the
independence and generation hypotheses of the known EGA lifting
criterion. Finiteness is needed at the assembly step; it cannot be
replaced by finite relative $p$-degree over an arbitrary base.

\section{Lifting and separated modules}

This section fixes the elementary consequences of formal smoothness
used in the obstructions. Formal smoothness implies projectivity of
$\Omega_{S/R}$ by the split-conormal criterion
\citep[Tag~031J]{Stacks}. A field extension is formally smooth
exactly when it is separable, by Cohen's theorem
\citep[$0_{\mathrm{IV}}$, 19.6.1, p.~100; necessity in 19.6.5.1, p.~103]{EGAIVone}; see also
\citet[Tags~0321--0322]{Stacks}. These are known results, used in
these exact forms.

\begin{lemma}[Algebra retracts]
\label{lemma-formal-smoothness-retract}
If $T\xrightarrow{i}S\xrightarrow{r}T$ are $R$-algebra maps
with $ri=1_T$ and $S$ is formally smooth over $R$, then $T$ is
formally smooth over $R$.
\end{lemma}
\begin{proof}
Given a test map $h:T\to C/J$, compose it with $r$ and lift the
resulting map on $S$. Composing that lift with $i$ gives a lift of
$h$, because $ri=1_T$.
\end{proof}

\begin{lemma}[Separation of projective modules]
\label{lemma-projective-module-principal-separation}
Let $R$ be a ring and $t\in R$. If $\bigcap_{N\geq0}t^N R=0$,
then every projective $R$-module $P$ satisfies
$\bigcap_{N\geq0}t^N P=0$.
\end{lemma}
\begin{proof}
Choose a split injection $j:P\to R^{(J)}$ into a free module. If
$x\in t^N P$ for every $N$, each coordinate of $j(x)$ belongs to
$t^N R$ for every $N$, hence is zero. Thus $j(x)=0$, and injectivity
gives $x=0$. No finite-generation condition on $P$ is used.
\end{proof}

\section{Infinitely many coefficient differentials}

This section proves the archive's nonsplitting assertion and then the
stronger obstruction to projectivity, without treating one as a
formal consequence of the other.

\begin{proposition}[Grothendieck's coefficient-map obstruction]
\label{proposition-coefficient-map-nonsplitting}
Let $k\subset K$ be fields of any characteristic, let $n\geq1$,
and let $A=K[[t_1,\ldots,t_n]]$. The natural $A$-linear map
\[
 \phi:A\otimes_K\Omega_{K/k}\longrightarrow\Omega_{A/k}
\]
is injective. It has an $A$-linear left inverse if and only if
$\dim_K\Omega_{K/k}$ is finite.
\end{proposition}
\begin{proof}
Choose a $K$-basis $(\omega_j)_{j\in J}$ of $\Omega_{K/k}$, and
write $\delta_j:K\to K$ for the coordinate derivations. Each
$\delta_j$ extends coefficient by coefficient to a $k$-derivation
$\overline\delta_j:A\to A$ which kills all the variables. The
Leibniz rule holds because the coefficient of each monomial in a
product of power series is a finite sum. Applying these derivations
to $\phi$ gives the coordinate inclusion
$A^{(J)}\hookrightarrow A^J$. This proves injectivity. If the basis is finite, its coordinate
derivations assemble into an $A$-linear map
$\Omega_{A/k}\to A^{(J)}=A\otimes_K\Omega_{K/k}$ whose composite
with $\phi$ is the identity. This proves the finite-dimensional
positive assertion.

Now suppose the basis is infinite and a left inverse $\rho$ exists and set
$D=\rho\circ d:A\to A^{(J)}$. Its restriction to $K$ is the
universal coefficient derivation. Put $t=t_1$. The element $D(t)$
has finite support. Recursively choose $a_i\in K$ and distinct
$q_i\in J$ for $i\geq1$ such that $q_i$ is outside the supports
of $D(t),D(a_1),\ldots,D(a_{i-1})$ and
$\delta_{q_i}(a_i)\ne0$. Such choices are possible because the
vectors $da$, $a\in K$, span the infinite-dimensional space
$\Omega_{K/k}$.

Let $D_q$ be the $q$th coordinate of $D$ and put
$f=\sum_{i\geq1}a_it^i$. For a chosen $q_i$, one has
$D_{q_i}(t)=0$ and $D_{q_i}(a_l)=0$ for $l<i$.
Applying the finite product rule to
$f=\sum_{l<N}a_lt^l+t^Ng_N$ gives
\[
 D_{q_i}(f)\equiv\sum_{l=i}^{N-1}\delta_{q_i}(a_l)t^l
                      \pmod{t^N A}\qquad(N>i).
\]
Its coefficient at order $i$ is nonzero. Thus $D(f)$ has a nonzero
coordinate at every $q_i$, contradicting $D(f)\in A^{(J)}$.
This completes the finite-support argument sketched in
Grothendieck's scans~024--025.
\end{proof}

\begin{corollary}[The relative lifting assertion in the notes]
\label{corollary-relative-formal-smoothness-obstruction}
If $\dim_K\Omega_{K/k}=\infty$ and $n\geq1$, then
$A=K[[t_1,\ldots,t_n]]$ is not formally smooth over $K$ relative
to $k$. Explicitly, there is a square-zero extension of $K$-algebras
$C\to A$ for which the identity of $A$ has a $k$-algebra lift but
has no $K$-algebra lift.
\end{corollary}
\begin{proof}
Set $M=A\otimes_K\Omega_{K/k}$ and give $C=A\oplus M$ the
square-zero multiplication
$(a,m)(a',m')=(aa',am'+a'm)$.
Give it the $K$-algebra structure
$c\mapsto(c,1\otimes dc)$ for $c\in K$.
Projection $C\to A$ is a $K$-algebra map with square-zero kernel
$M$, and $a\mapsto(a,0)$ is a $k$-algebra lift of the identity.
A $K$-algebra lift would have the form $a\mapsto(a,D(a))$ for a
$k$-derivation $D:A\to M$ restricting to $c\mapsto1\otimes dc$
on $K$. Its universal map $\Omega_{A/k}\to M$ would be a left
inverse of $\phi$, contrary to
Proposition~\ref{proposition-coefficient-map-nonsplitting}.
\end{proof}

\begin{example}[A direct sum and its completion]
\label{example-direct-sum-completion-vector}
For $A=K[[t_1,\ldots,t_n]]$, $n\geq1$, and $t=t_1$, the sequence
$(t,t^2,t^3,\ldots)$ defines an element of the $t$-adic completion
of $A^{(\mathbf N_{>0})}$ which does not belong to that direct sum.
\end{example}

Its finite partial sums are $t$-adically Cauchy, whereas each element
of the direct sum has finite support. The coefficient sequence
therefore lies in the completion and not in the original module.
This is the power-series instance of the noncompleteness mechanism
in \citet[Lemma~3.31]{DattaOlander2025}; it also explains the
direct-sum obstruction in Grothendieck's scan~025.

\begin{proposition}[Nonprojectivity from coefficient differentials]
\label{proposition-infinite-coefficient-differentials}
Under the same hypotheses, if $\dim_K\Omega_{K/k}$ is infinite,
then $\Omega_{A/k}$ is not projective.
\end{proposition}
\begin{proof}
Suppose it is projective, and choose a split injection
$j:\Omega_{A/k}\to M=A^{(J)}$. Set
$\mathfrak m=(t_1,\ldots,t_n)$ and $t=t_1$.
The coefficient inclusion $K\to A$ and augmentation $A\to K$
show that
\[
 \Omega_{K/k}\longrightarrow\Omega_{A/k}\otimes_A K
\]
is split injective: the map back induced by augmentation sends
each $da$ to itself. The split injection $j$ stays injective after
tensoring with $K$. Consequently the images of $j(da)$ modulo
$\mathfrak mM$, for $a\in K$, span an infinite-dimensional
subspace of $M/\mathfrak mM$.

For $q\in J$, let $D_q:A\to A$ be the $q$th coordinate of
$j\circ d$. Recursively choose $a_i\in K$ and distinct $q_i\in J$
outside the supports of $j(dt),j(da_1),\ldots,j(da_{i-1})$, with
$D_{q_i}(a_i)\notin\mathfrak m$. The infinite-dimensional subspace
just identified cannot be contained in any finite set of
coordinates, so each step is possible.

Each $D_{q_i}$ kills $t$. For $f=\sum_{i\geq1}a_it^i$, the finite
product rule applied to its truncation through order $i$ gives
\[
 D_{q_i}(f)\equiv t^iD_{q_i}(a_i)\pmod{t^{i+1}A}.
\]
The factor $D_{q_i}(a_i)$ is a unit in $A$, so this coordinate is
nonzero. There are infinitely many such coordinates, contradicting
$j(df)\in A^{(J)}$.
Only derivations with target $A$ were used in the truncation argument;
no continuity of derivations into arbitrary modules was assumed.
\end{proof}

\section{Characteristic zero}

This section constructs the nonzero infinitely divisible differential
which proves Theorem~A, even when the coefficient differential space
is finite-dimensional.

\begin{lemma}[The formal exponential]
\label{lemma-formal-exponential-transcendence}
For a characteristic-zero field $K$, the series
$f=\sum_{m\geq0}t^m/m!$ is transcendental over $K(t)$.
\end{lemma}
\begin{proof}
Suppose $f$ is algebraic, and let
\[
 P(Y)=Y^d+\sum_{j=0}^{d-1}a_j(t)Y^j\in K(t)[Y]
\]
be its monic minimal polynomial. Then $d>0$ and $a_0\ne0$.
The coefficientwise derivation on $K((t))$ gives $f'=f$.
Differentiating $P(f)=0$ gives $Q(f)=0$, where
\[
 Q(Y)=dY^d+\sum_{j=0}^{d-1}\bigl(a'_j+j a_j\bigr)Y^j.
\]
The polynomial $Q-dP$ has degree less than $d$ and vanishes at $f$,
so it is zero. Its constant coefficient says $a_0'=d a_0$.
Writing $a_0=u/v$ with nonzero $u,v\in K[t]$ gives
$u'v-uv'=d uv$. The left side has degree at most
$\deg u+\deg v-1$, while the right side has degree
$\deg u+\deg v$, since $d\ne0$ in $K$. This is impossible.
\end{proof}

\begin{proof}[Proof of Theorem~A]
Put $t=t_1$, $f=\exp(t)$, and
$\eta=df-f\,dt\in\Omega_{A/k}$. For $N\geq1$, write
\[
 f=P_N+t^N g_N,\qquad
 P_N=\sum_{m=0}^{N-1}\frac{t^m}{m!},\qquad g_N\in K[[t]].
\]
The coefficients of $P_N$ belong to $\QQ\subset k$.
Coefficientwise differentiation, which is a specific derivation of
power series, gives
$f=P_N'+Nt^{N-1}g_N+t^N g_N'$.
The finite product rule for the universal derivation therefore gives
\[
 \eta=t^N\bigl(dg_N-g_N'\,dt\bigr).
\]
Thus $\eta\in\bigcap_N t^N\Omega_{A/k}$.

It remains to show that $\eta\ne0$. The variables $t_2,\ldots,t_n$
are algebraically independent over $K((t_1))$: expand a polynomial
relation as a series in those variables and compare coefficients.
Together with Lemma~\ref{lemma-formal-exponential-transcendence},
this shows that $t_1,\ldots,t_n,f$ are algebraically independent
over $K$ in $F=\Frac(A)$. Extend this family to a transcendence
basis $\mathcal T$ of $F/K$. There is a $K$-derivation on
$K(\mathcal T)$ taking $f$ to $1$ and every other basis element
to $0$. It extends to $F$, since $F/K(\mathcal T)$ is separable
algebraic; this is the usual extension of derivations supplied by
the split differential sequence and formal smoothness of separable
fields \citep[Tags~031K, 0321]{Stacks}.

Restrict this derivation to $A$. The induced $A$-linear map
$\Omega_{A/k}\to F$ sends $\eta$ to $1$, proving nonvanishing.
The ring $A$ is $t_1$-adically separated, so
Lemma~\ref{lemma-projective-module-principal-separation}
rules out projectivity. The known projectivity consequence of
formal smoothness then rules out discrete formal smoothness.
\end{proof}

\section{Infinite absolute degree in characteristic \texorpdfstring{$p$}{p}}

This section handles the obstruction which can persist even when the
relative coefficient differential space is finite-dimensional.

For a characteristic-$p$ field extension $F/k$, the $p$-basis
theorem \citep[Tag~07P2]{Stacks} gives
\begin{equation}
\label{equation-kernel-universal-derivation}
 \ker(d:F\to\Omega_{F/k})=kF^p.
\end{equation}
Indeed, set $E=kF^p$ and expand in the monomials of a relative
$p$-basis. The corresponding partial derivations kill $E$ and
annihilate an element simultaneously exactly when its expansion
has only the constant monomial. This is the immediate kernel
form of the cited theorem.

\begin{lemma}[The coefficient-compositum obstruction]
\label{lemma-frobenius-coefficient-obstruction}
Let $k\subset K$ have characteristic $p>0$ and assume
$[kK^p:K^p]$ is infinite. Then
$\Omega_{K[[t]]/k}$ contains a nonzero element in
$\bigcap_{N\geq0}t^N\Omega_{K[[t]]/k}$.
\end{lemma}
\begin{proof}
The $K^p$-linear span of $k$ in $K$ is the field $kK^p$.
It is a subring, and if $a\ne0$ belongs to it, then
$a^{-1}=a^{p-1}/a^p$ belongs to it because $a^p\in K^p$.
Choose $a_i\in k$, $i\geq1$, linearly independent over $K^p$,
and put
\[
 f=\sum_{i\geq1}a_it^{pi},\qquad \eta=df.
\]
Subtracting any finite initial sum leaves a multiple of $t^{pN}$.
All its subtracted coefficients have zero differential, as do
$p$th powers of $t$, so $\eta\in t^{pN}\Omega_{K[[t]]/k}$
for every $N$.

Let $F=K((t))$. One has $F^p=K^p((t^p))$ and
\begin{equation}
\label{equation-finite-coefficient-compositum}
 KF^p=\bigcup_{E_0}E_0((t^p)),
\end{equation}
where $E_0$ ranges over the intermediate fields
$K^p\subset E_0\subset K$ finite over $K^p$.
Every element of the compositum uses only finitely many constants
from $K$, and these generate a finite extension of $K^p$ because
each has its $p$th power in $K^p$. This proves one containment.
Conversely, expanding coefficients in a finite $K^p$-basis of $E_0$
expresses each series in $E_0((t^p))$ as a finite linear combination
of series in $K^p((t^p))$. This proves the other containment.

The coefficients $a_i$ cannot all belong to any finite-dimensional
$E_0$, so $f\notin KF^p$, and hence $f\notin kF^p$.
Equation~\eqref{equation-kernel-universal-derivation} shows that
$df$ has nonzero image in $\Omega_{F/k}$. It is therefore already
nonzero in $\Omega_{K[[t]]/k}$.
\end{proof}

\section{The exact positive-characteristic criterion}

This section deduces the relative classification from Tanimoto's
published theorem and computes its differential basis using EGA's
established $p$-basis criterion.
For a reduced $k$-algebra $B$ of characteristic $p$, that theorem
says: if the multiplication map
\[
 k\otimes_{k^p}B^p\longrightarrow B
\]
is injective and $B$ has a $p$-basis relative to $k$, then $B/k$ is
formally smooth \citep[$0_{\mathrm{IV}}$, 21.2.7, pp.~159--160]{EGAIVone}.
Here a relative $p$-basis means that its monomials form a basis over
$kB^p$. The displayed map is the relative Frobenius map after the
Frobenius identification of the reduced algebra with its image.
Its differential consequence is EGA 21.2.5: the differentials of
that $p$-basis freely generate $\Omega_{B/k}$.

\begin{lemma}[Adjusting the coefficient field of a lift]
\label{lemma-coefficient-field-lift-adjustment}
Let $k\subset K$ be fields and $A$ a $K$-algebra. Suppose that
$A/k$ is formally smooth and that
$A\otimes_K\Omega_{K/k}\to\Omega_{A/k}$ has an $A$-linear left
inverse. Then $A/K$ is formally smooth.
\end{lemma}
\begin{proof}
Let $C$ be a $K$-algebra, $J^2=0$, and $h:A\to C/J$ a
$K$-algebra map. A $k$-algebra lift $\widetilde h:A\to C$ exists.
Write $\sigma:K\to C$ for the given coefficient map.
The difference $\delta=\sigma-\widetilde h|_K:K\to J$ is a
$k$-derivation: the product of any two differences belongs to
$J^2=0$. Here $J$ has its $A$-module structure through $h$.
The left inverse extends the corresponding map
$A\otimes_K\Omega_{K/k}\to J$ to an $A$-linear map
$\Omega_{A/k}\to J$, hence extends $\delta$ to a derivation
$D:A\to J$. The map $\widetilde h+D$ is a ring homomorphism,
because $J^2=0$, agrees with $\sigma$ on $K$, and reduces to $h$.
It is the required $K$-algebra lift.
\end{proof}

This is the coefficient-field form of the standard derivation
adjustment in the relative lifting criterion. It permits an explicit
comparison with the published same-ring theorem.

\begin{proof}[Proof of Theorem~B]
Suppose first that $A/k$ is formally smooth. Its coefficient field
$K$ is a $k$-algebra retract, so
Lemma~\ref{lemma-formal-smoothness-retract} and Cohen's field theorem
imply that $K/k$ is separable.
Projectivity of $\Omega_{A/k}$ and
Proposition~\ref{proposition-infinite-coefficient-differentials}
force $\dim_K\Omega_{K/k}<\infty$.
Proposition~\ref{proposition-coefficient-map-nonsplitting} supplies
a left inverse for the coefficient map. By
Lemma~\ref{lemma-coefficient-field-lift-adjustment}, $A/K$ is
formally smooth. Tanimoto's Theorem~3.2, applied to the coefficient
field $K$, therefore gives $[K:K^p]<\infty$.

Conversely, if $K/k$ is separable and $[K:K^p]<\infty$, Cohen's
theorem makes $K/k$ formally smooth and Tanimoto's Theorem~3.2
makes $A/K$ formally smooth. Their composition is formally smooth
by EGA 19.3.5(ii). This proves the relative classification as a
deduction from the published same-ring theorem.

For the asserted basis, we check explicitly the coefficient assembly
which also verifies the hypotheses of EGA's $p$-basis criterion.
Separability gives an injection
\[
 K\otimes_k\Omega_{k/\FF_p}\longrightarrow\Omega_{K/\FF_p}
 \quad\text{\citep[Tag~0322]{Stacks}}.
\]
By Tag~07P2, a $p$-basis of $k$ remains $p$-independent in $K$.
It is finite, since $K$ has finite absolute $p$-degree, and extends
to a finite absolute $p$-basis
$c_1,\ldots,c_r,b_1,\ldots,b_s$ of $K$.

Every $f\in A$ has a unique expression
\begin{equation}
\label{equation-finite-frobenius-expansion}
 f=\sum_{\substack{0\leq\alpha_j,\beta_l,\gamma_i<p}}
        c^\alpha b^\beta t^\gamma
        g_{\alpha\beta\gamma}(t)^p,
 \qquad g_{\alpha\beta\gamma}\in A.
\end{equation}
To construct it, write the coefficient of each monomial of $f$ in
the $K^p$-basis $c^\alpha b^\beta$ and separate the variable
exponents modulo $p$. The remaining coefficient has a unique
$p$th root in $K$. Assemble those roots into
$g_{\alpha\beta\gamma}$. There are only finitely many triples
$(\alpha,\beta,\gamma)$, which is why the assembly gives a finite
sum of power series. Independence follows by reversing the
coefficient comparison. Thus $c,b,t$ is an absolute $p$-basis of $A$.

The $c$-monomials form a $k^p$-basis of $k$ and are independent over
$A^p$ by this same expansion. Therefore
$k\otimes_{k^p}A^p\to A$ is injective. Its image is $R=kA^p$,
and the $b,t$-monomials form an $R$-basis of $A$.
EGA 21.2.7 now gives formal smoothness of $A/k$.
EGA 21.2.5 gives the asserted free basis of $\Omega_{A/k}$.
This applies the known lifting theorem; no additional hypothesis
on the test algebra or its square-zero ideal has been introduced.
\end{proof}

\section{The boundary cases and the archive formulations}

This section makes the perfect-base, inseparable and zero-dimensional
boundaries explicit.

\begin{corollary}[The finite-relative-basis boundary]
\label{corollary-imperfect-base-relative-basis-counterexample}
Let $k=K=\FF_p(s_1,s_2,\ldots)$ with the $s_i$ algebraically
independent. Its relative $p$-basis over $k$ is empty, but
$K[[t_1,\ldots,t_n]]$ is not formally smooth over $k$ for any
$n\geq1$; the variables alone do not form a relative $p$-basis of
this power-series algebra over $k$.
If instead $k$ is perfect, then for every field extension
$K/k$ and every $n\geq1$, this power-series algebra is formally
smooth over $k$ exactly when $K/k$ has a finite relative $p$-basis.
\end{corollary}
\begin{proof}
For the displayed rational function field, the monomials in finitely
many $s_i$ with exponents less than $p$ are linearly independent over
$K^p$. In particular $[K:K^p]=\infty$, and Theorem~B applies.
The concrete infinitely divisible nonzero differential is
$\eta=d(\sum_{i\geq1}s_i t_1^{pi})$ from
Lemma~\ref{lemma-frobenius-coefficient-obstruction}.
It stays nonzero after adjoining the other variables, since setting
them to zero is a retraction. Every coordinate derivation
$\partial/\partial t_j$ annihilates $\eta$. If $\eta$ were in the
span of the $dt_j$, these derivations would make every coefficient
zero, a contradiction. Thus those differentials do not generate,
and EGA 21.2.5 rules out the asserted relative $p$-basis.
If $k$ is perfect, every extension $K/k$ is separable and
$k\subset K^p$. Hence $kK^p=K^p$, and finite relative $p$-degree
is the same as finite absolute $p$-degree. Apply Theorem~B again.
\end{proof}

\begin{example}[Free differentials without formal smoothness]
\label{example-inseparable-free-differentials}
Let $k=\FF_p(s)$, let $K=\FF_p(u)$ with $u^p=s$, and let
$A=K[[t]]$. Then
$\Omega_{A/k}=A\,du\oplus A\,dt$, but $A/k$ is not formally smooth.
\end{example}
\begin{proof}
The two elements $u,t$ form an absolute $p$-basis of $A$, by
separating coefficient and variable exponents modulo $p$.
Every element of $k=\FF_p(u^p)$ belongs to $A^p$, so this is also
a relative $p$-basis over $k$.
EGA 21.2.5 gives the stated differential module. The extension
$K/k$ is inseparable, and $K$ is a $k$-algebra retract of $A$.
Cohen's field theorem and
Lemma~\ref{lemma-formal-smoothness-retract} therefore rule out
formal smoothness. Projectivity of differentials does not replace
the separability hypothesis in Theorem~B.
\end{proof}

\begin{proposition}[The zero-variable boundary]
\label{proposition-zero-variable-boundary}
For $n=0$, the algebra in Theorems~A and~B is $K$ itself. It is
formally smooth over $k$ exactly when $K/k$ is separable, and
$\Omega_{K/k}$ is always a free $K$-module. In characteristic zero
every such extension is formally smooth.
\end{proposition}

This is Cohen's field theorem, EGA 19.6.1, and the fact that a vector
space is free; no additional proof is needed.
The uncertain inequality in the transcription of scan~023 reads
$\dim A>0$ or $\dim A\geq0$. The first formulation is answered
by Theorem~A. The second, if it includes fields, is false by this
zero-variable boundary. No choice of the doubtful sign changes the
positive-dimensional conclusion.

For the perfect-base branch of the heavily revised discussion on
scan~022, the proposed positive assertion is correct. For its broader
separable-extension branch over an arbitrary imperfect base, finite
relative $p$-degree must be strengthened to finite absolute
$p$-degree, as in Theorem~B.
Scans~024--025 concern the coefficient map, whose failure to split
is proved directly above. These conclusions leave no undecided
power-series case within the hypotheses of Theorems~A and~B.
The broader classification of topologically formally smooth
Noetherian algebras is a different question.

\section*{Method and records}

This paper is AI-produced by GPT-6 Astra (OpenAI), ChatGPT Pro mode,
on 29 November 2026.
The two main statements were separately reconstructed from their
statements alone by a fresh instance of the same model before the
earlier target proofs were consulted. These are same-model checks,
not formal verification. Before posting, on 30 November 2026, Claude Opus~5.5 (Anthropic) at effort max read every proof and every page and checked the statement of Tanimoto's Theorem~3.2 against its printed text; the citations of EGA were checked against the French edition of the EGA, FGA and SGA site
\url{https://kokunoyumeto.github.io/ega-fga-sga/}, and one locator was corrected.
No human has checked this paper.
The supporting records are available through \url{\workbenchurl};
the permanent record address is \url{\recordurl}.
Our text is dedicated to the public domain under CC0~1.0.
The cited authors retain their own rights.


\begin{thebibliography}{}

\bibitem[Datta and Olander, 2025]{DattaOlander2025}
Datta, R. and Olander, N. (2025).
\newblock A characteristic $p$ analog of formal lifting properties.
\newblock arXiv:2512.00648v3, 15 December 2025.
\newblock Published version: International Mathematics Research Notices,
  2026(15), rnag167.

\bibitem[Grothendieck, nd]{Grothendieck22}
Grothendieck, A. (n.d.).
\newblock Montpellier manuscripts, cote 22.
\newblock Scans 020 and 022--025; printed pages 19 and 21--24.

\bibitem[Grothendieck and Dieudonn{\'e}, 1964]{EGAIVone}
Grothendieck, A. and Dieudonn{\'e}, J. (1964).
\newblock {\'E}l{\'e}ments de g{\'e}om{\'e}trie alg{\'e}brique. {IV}: {\'E}tude
  locale des sch{\'e}mas et des morphismes de sch{\'e}mas, premi{\`e}re partie.
\newblock {\em Publications Math{\'e}matiques de l'IH{\'E}S}, 20:5--259.

\bibitem[Tanimoto, 1984]{Tanimoto1984}
Tanimoto, H. (1984).
\newblock Smoothness of {Noetherian} rings.
\newblock {\em Nagoya Mathematical Journal}, 95:163--179.

\bibitem[{The Stacks Project Authors}, 2026]{Stacks}
{The Stacks Project Authors} (2026).
\newblock {The Stacks Project}.

\end{thebibliography}
\end{document}